\documentclass[11pt,a4paper]{amsart}
\usepackage{amssymb}
\usepackage{enumitem}
\usepackage[margin=1.2in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\cK}{\mathcal{K}}
\newcommand{\bE}{\mathbf{E}}
\newcommand{\bO}{\mathbf{O}}
\newcommand{\bU}{\mathbf{U}}
\newcommand{\bV}{\mathbf{V}}
\newcommand{\half}{\tfrac12}
\newcommand{\hypZ}{\textup{(Z)}}
\newcommand{\hypZZ}{\textup{(Z$_2$)}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\sect}{$\mathsection$}

\begin{document}

\title[Parity families of gamma derivatives at half-integers]{Parity families of gamma derivatives\\ at half-integers}

\author{Aymen Mouaden}
\address{\'Ecole Polytechnique F\'ed\'erale de Lausanne (EPFL), 1015 Lausanne, Switzerland}
\email{aymen.mouaden@epfl.ch}

\date{December 16, 2026}

\begin{abstract}
Assume that the numbers $\pi,\zeta(3),\zeta(5),\dots$ are algebraically independent, as asserted in
a recent preprint of OpenAI. Under this hypothesis, Fradin and Bendahi proved that among the
families of even-order and of odd-order derivatives of the gamma function at the positive integers
at most one is algebraically dependent, and they asked for extensions to rational arguments. We
prove the same statement at the half-integers, for the derivatives normalised by the value
of~$\Gamma$. To this end we put the argument of Fradin and Bendahi in an axiomatic form and verify
its analytic input, a positivity property, for the secant series, where it follows from the
product formulas for the sine and the cosine. If moreover $\log 2$ is algebraically independent of
the numbers above, it follows at once that at most one family is algebraically dependent among
those attached to all positive integers and half-integers together. Nothing is assumed about
Euler's constant.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Background}
Let $\gamma$ be Euler's constant and $\psi=\Gamma'/\Gamma$ the digamma function. The logarithm of
the gamma function has the expansions
\begin{align}
\log\Gamma(1-t)&=\gamma\,t+\sum_{j\ge2}\frac{\zeta(j)}{j}\,t^j &&(|t|<1),\label{eq:one}\\
\log\frac{\Gamma(\half-t)}{\Gamma(\half)}&=(\gamma+2\log2)\,t+\sum_{j\ge2}\frac{(2^j-1)\,\zeta(j)}{j}\,t^j
&&(|t|<\half),\label{eq:half}
\end{align}
where $\Gamma(\half)=\sqrt\pi$. Since $\zeta(2i)$ is a rational multiple of $\pi^{2i}$, every
derivative $\Gamma^{(n)}(1)$ is a polynomial with rational coefficients in $\gamma$, $\pi^2$,
$\zeta(3)$, $\zeta(5)$, \dots, and every quotient $\Gamma^{(n)}(\half)/\Gamma(\half)$ is such a
polynomial in $\gamma+2\log 2$, $\pi^2$, $\zeta(3)$, $\zeta(5)$, \dots{} By the functional equation,
the same holds at all positive integers and half-integers. It is not known whether $\gamma$ is
irrational~\cite{La}. The other constants are governed by the following two statements, which we
name as in~\cite{Su}:
\begin{itemize}[leftmargin=3.4em,itemsep=2pt,topsep=4pt]
\item[\hypZ] the numbers $\pi,\ \zeta(3),\ \zeta(5),\ \zeta(7),\dots$ are algebraically independent over $\Q$;
\item[\hypZZ] the numbers $\pi,\ \log 2,\ \zeta(3),\ \zeta(5),\ \zeta(7),\dots$ are algebraically independent over $\Q$.
\end{itemize}
Algebraic independence over $\Q$ is equivalent to algebraic independence over the field $\Qbar$ of
algebraic numbers. Statement \hypZ{} is the main theorem of the preprint~\cite{OAI}; the status of
\hypZZ{} is discussed in Section~\ref{ss:comments}. In this note both are hypotheses, and each
result says which one it uses.

What can be said about the derivatives of $\Gamma$ without any information on $\gamma$? Assuming
\hypZ, Fradin and Bendahi~\cite{FB} gave two answers at the positive integers. First, the linear
relations with algebraic coefficients among $1,\Gamma'(1),\Gamma''(1),\dots$ form a space of dimension
at most one. Second, group the derivatives of $\Gamma$ at an integer $a\ge1$ into the family of those
of even order at least two and the family of those of odd order at least three; then, among all
these families, at most one is algebraically dependent. The separation by parity is forced: the
$2N$ numbers $\Gamma'(a),\dots,\Gamma^{(2N)}(a)$ are polynomials in only $N+1$ constants. Fradin and
Bendahi ask for extensions to rational arguments \cite[Problem~6.5]{FB} and point out that $\log 2$
already enters at~$\half$. In a preprint posted almost simultaneously, Sun~\cite{Su} proved the
linear statement both at $1$ and at $\half$: under \hypZ, the linear relations among $1$, $\sqrt\pi$
and the derivatives of $\Gamma$ at $\half$ form a space of dimension at most one. Under \hypZZ{} he
obtains the same bound for the derivatives at $1$ and $\half$ taken together. He deduces that,
under \hypZZ, at most one of the derivatives of order at least two of $\Gamma$ at the positive
integers and half-integers is an algebraic number \cite[Theorem~1.1]{Su}, and he gives lower bounds for the
transcendence degree of fields generated by derivatives of prescribed orders
\cite[Theorem~1.3]{Su}; we come back to these two statements in Section~\ref{ss:comments}. The
present note treats the question that these works leave open at half-integers, that of the parity
families.

Earlier results on these numbers are of a different kind. Murty and Saradha~\cite{MS} studied the
transcendence of the values of $\psi$ at rational arguments. Powers~\cite{P1,P2} proved
unconditionally that for every $q\in\half\Z\setminus\Z_{\le0}$ the sequence $(\Gamma^{(n)}(q))_{n\ge1}$
contains infinitely many transcendental numbers, with density estimates in~\cite{P2,P3}. Fischler
and Rivoal~\cite{FR} derived transcendence results for the values of $\Gamma$ and of its derivatives
from a conjecture on the values of $E$-functions and of arithmetic Gevrey series of order one.

\subsection{Results}\label{ss:results}
For $s\in\half\Z\setminus\Z_{\le0}$ we consider the two families
\[
\cE_s=\Bigl(\frac{\Gamma^{(2n)}(s)}{\Gamma(s)}\Bigr)_{n\ge1},\qquad
\cO_s=\Bigl(\frac{\Gamma^{(2n+1)}(s)}{\Gamma(s)}\Bigr)_{n\ge1}.
\]
Thus $\cO_s$ starts with the third derivative. The number $\Gamma(s)$ is a nonzero rational number
if $s$ is an integer, and a nonzero rational multiple of $\sqrt\pi$ otherwise; for integer $s$ the
two families are, up to nonzero rational factors, those of~\cite{FB}. A family is
\emph{algebraically dependent} if one of its finite subfamilies is algebraically dependent
over~$\Q$.

\begin{theorem}\label{thm:half}
Assume \hypZ. Among the families $\cE_s$ and $\cO_s$, taken over all positive half-integers
$s\in\{\half,\frac32,\frac52,\dots\}$ and both parities, at most one is algebraically dependent.
\end{theorem}

For example, with $\theta=\gamma+2\log 2$, the first members of $\cE_{1/2}$ and $\cO_{1/2}$ are
\[
\frac{\Gamma''(\half)}{\Gamma(\half)}=\theta^2+\frac{\pi^2}{2},\qquad
\frac{\Gamma'''(\half)}{\Gamma(\half)}=-\theta^3-\frac{3\pi^2}{2}\,\theta-14\,\zeta(3).
\]
Theorem~\ref{thm:half} says for instance that if the numbers $\Gamma^{(2n)}(\half)/\Gamma(\half)$,
$n\ge1$, satisfy a polynomial relation, then the numbers $\Gamma^{(2n+1)}(\half)/\Gamma(\half)$, $n\ge1$,
are algebraically independent, and so are both families at each of the points
$\frac32,\frac52,\dots$

\begin{corollary}\label{thm:joint}
Assume \hypZZ. Among the families $\cE_s$ and $\cO_s$, taken over all positive integers and
half-integers $s\in\{\half,1,\frac32,2,\dots\}$ and both parities, at most one is algebraically
dependent.
\end{corollary}

Here two families at integers are handled by \cite[Theorem~1.2]{FB} and two families at
half-integers by Theorem~\ref{thm:half}. That a family at an integer and a family at a half-integer
are not both dependent is elementary: the first event forces $\gamma$, and the second
$\gamma+2\log 2$, to be algebraic over the field generated by $\pi$ and the odd zeta values, and
under \hypZZ{} these two properties exclude each other (Proposition~\ref{thm:cross}). The same
remark is the first step of the proof of the joint linear statement of~\cite{Su}. As in \cite{FB}
we expect that there is no dependent family at all.

\subsection{Comments}\label{ss:comments}
\emph{Single values and transcendence degrees.} Two results of \cite{Su} concern the same numbers.
First, under \hypZZ{} there is at most one pair $(s,n)$, with $s$ a positive integer or half-integer
and $n\ge2$, such that $\Gamma^{(n)}(s)$ is algebraic \cite[Theorem~1.1]{Su}; the argument also
covers the quotients $\Gamma^{(n)}(s)/\Gamma(s)$, see Remark~\ref{rem:values}. Second, choose for
each $i\in\{1,\dots,d\}$ one of the orders $2i+1$, $2i+2$ and a point of $\half\Z\setminus\Z_{\le0}$;
under \hypZZ{} the corresponding $d$ derivatives, together with $\Gamma'(1)$, $\Gamma''(1)$ and
$\Gamma'(\half)$, generate a field of transcendence degree $d+2$ or $d+3$ over $\Q$
\cite[Theorem~1.3]{Su}. The normalisation plays no role in this statement, because $\sqrt\pi$ is
algebraic over $\Q(\Gamma'(1),\Gamma''(1))$. It follows that any $m$ members of order at least three
of one of the families $\cE_s$, $\cO_s$ generate a field of transcendence degree at least $m-1$.
So every family is close to being algebraically independent, whereas Theorem~\ref{thm:half} and
Corollary~\ref{thm:joint} assert that all families but at most one are algebraically independent.
Neither statement implies the other.

\emph{Normalisation.} At a half-integer $s$ we divide by $\Gamma(s)\in\Q^\times\sqrt\pi$; this is
what makes the Taylor coefficients polynomials in the constants of~\eqref{eq:half}. We do not know
whether Theorem~\ref{thm:half} and Corollary~\ref{thm:joint} hold for the families
$(\Gamma^{(2n)}(s))_{n\ge1}$ and $(\Gamma^{(2n+1)}(s))_{n\ge1}$ themselves when $s$ is a
half-integer; see Remark~\ref{rem:unnormalised}.

\emph{The first derivative.} As in \cite{FB}, the odd families start with the third derivative.
The number $\Gamma'(s)/\Gamma(s)=\psi(s)$ differs from $-\gamma$, or from $-\gamma-2\log 2$, by a
rational number; if $\gamma$ were algebraic, every family
$(\Gamma^{(2n+1)}(a)/\Gamma(a))_{n\ge0}$ at an integer $a\ge1$ would contain an algebraic number.

\emph{Negative half-integers.} Theorem~\ref{thm:half} extends to all $s\in\half+\Z$, except that
nothing is claimed for two families of the same parity at $s$ and $1-s$
(Theorem~\ref{thm:halfgeneral}). For even families these two are equivalent, and for odd families
the method cannot separate them (Proposition~\ref{prop:reflection}).

\emph{The hypotheses.} Statement \hypZ{} is the main theorem of~\cite{OAI}, which is accompanied by
a formalisation in Lean; we have not examined its proof. Statement \hypZZ{} is stronger. It is not
among the main statements of~\cite{OAI}. Sun \cite[Proposition~5.1]{Su} derives it from three
results of the collection of preprints to which \cite{OAI} belongs; the Lean library accompanying
\cite{OAI} contains a statement of the algebraic independence of $\pi$, the logarithms of the prime
numbers and the odd zeta values (\texttt{baseValues\_independent}, relative to hypotheses packaged
in that library); and Li~\cite{LX} announces a theorem, formalised relative to that library,
which contains \hypZZ. We have not checked any of these sources. Apart from \hypZ{} and \hypZZ, the
proofs below use only classical properties of the gamma function and, for
Corollary~\ref{thm:joint}, the theorem of~\cite{FB} quoted above.

\subsection{Method}
As in \cite{FB} we replace the constants by indeterminates: $X$ for $\gamma+2\log 2$, $T$ for
$\pi^2/2$ and $Z_3,Z_5,\dots$ for the numbers $(2^j-1)\zeta(j)$. The Taylor coefficients of
$\Gamma(s-t)/\Gamma(s)$ become polynomials, and under \hypZ{} the kernel of the evaluation map is a
principal ideal, because only $X$ is out of control. Two dependent families then yield two
irreducible polynomials, written in two different coordinate systems, that differ by a unit. One
differentiates this identity along a derivation adapted to the first coordinate system and compares
orders of growth at infinity in the second. All this is the method of \cite[\sect4]{FB}; its analytic
input is the positivity of the coefficients of a few power series attached to
$\sqrt{6w}/\sin\sqrt{6w}$. In Section~\ref{sec:axiomatic} we state the method for an arbitrary
series in place of this one (Theorem~\ref{thm:abstract}). At half-integers the relevant series is
$1/\cos\sqrt{2w}$, for which the positivity is an immediate consequence of the product formulas for
the sine and the cosine (Lemma~\ref{lem:secant}); this gives Theorem~\ref{thm:half}.
Corollary~\ref{thm:joint} needs no further idea; its short proof is given in
Section~\ref{sec:joint}.

Section~\ref{sec:complements} contains complements: the pairs $\{s,1-s\}$, remarks on the
normalisation, and a statement for all denominators $M\ge2$ about the product
$\prod_{a=1}^{M-1}\Gamma(\frac aM-t)$ (Proposition~\ref{prop:denominators}). The appendix describes
the computer checks of the ancillary file \texttt{verify.py}.

\section{Taylor coefficients at integers and half-integers}\label{sec:taylor}

Throughout, $k=\Qbar$ is the field of algebraic numbers in the field of complex numbers, $u$ stands
for $t^2$, and $[w^i]S$ denotes the coefficient of $w^i$ in a power series $S$. Square roots of
power series with constant term one are chosen with constant term one.

\subsection{The two base points}
Consider the power series
\[
C_1(w)=\frac{\sqrt{6w}}{\sin\sqrt{6w}}=1+w+\tfrac{7}{10}w^2+\cdots,\qquad
C_{1/2}(w)=\frac{1}{\cos\sqrt{2w}}=1+w+\tfrac56w^2+\tfrac{61}{90}w^3+\cdots,
\]
which have rational coefficients, and the constants
\[
\begin{array}{llll}
s_0=1:\quad&\xi_1=\gamma,&\rho_1=\zeta(2)=\pi^2/6,&z_{1,j}=\zeta(j),\\[2pt]
s_0=\half:\quad&\xi_{1/2}=\gamma+2\log 2,\quad&\rho_{1/2}=3\,\zeta(2)=\pi^2/2,\quad&z_{1/2,j}=(2^j-1)\,\zeta(j).
\end{array}
\]

\begin{lemma}\label{lem:expansion}
For $s_0\in\{1,\half\}$ and $|t|<s_0$,
\[
\frac{\Gamma(s_0-t)}{\Gamma(s_0)}=\sqrt{C_{s_0}(\rho_{s_0}t^2)}\;
\exp\Bigl(\xi_{s_0}\,t+\sum_{i\ge1}\frac{z_{s_0,2i+1}}{2i+1}\,t^{2i+1}\Bigr).
\]
\end{lemma}

\begin{proof}
For $x>0$ and $j\ge2$ let $\zeta(j,x)=\sum_{m\ge0}(m+x)^{-j}$. The derivatives of $\psi$ are
$\psi^{(j-1)}(x)=(-1)^j(j-1)!\,\zeta(j,x)$, so that
$\log\Gamma(s_0-t)-\log\Gamma(s_0)=-\psi(s_0)\,t+\sum_{j\ge2}\zeta(j,s_0)\,t^j/j$ for $|t|<s_0$. As
$\psi(1)=-\gamma$, $\psi(\half)=-\gamma-2\log2$, $\zeta(j,1)=\zeta(j)$ and
$\zeta(j,\half)=(2^j-1)\zeta(j)$, this gives \eqref{eq:one} and \eqref{eq:half}; see
\cite[\sect5.4, \sect5.15]{DLMF}. The terms of even degree add up to
$\half\log\bigl(\Gamma(s_0-t)\Gamma(s_0+t)/\Gamma(s_0)^2\bigr)$, and by the reflection formula
\cite[\sect5.5]{DLMF}
\[
\Gamma(1-t)\,\Gamma(1+t)=\frac{\pi t}{\sin\pi t}=C_1(\rho_1t^2),\qquad
\frac{\Gamma(\half-t)\,\Gamma(\half+t)}{\Gamma(\half)^2}=\frac{1}{\cos\pi t}=C_{1/2}(\rho_{1/2}t^2).\qedhere
\]
\end{proof}

\subsection{Shifts}\label{ss:shifts}
Let $s\in\half\Z\setminus\Z_{\le0}$ and let $s_0\in\{1,\half\}$ be its \emph{base point}, defined by
$s-s_0\in\Z$. By the recurrence $\Gamma(x+1)=x\Gamma(x)$,
\begin{equation}\label{eq:shift}
\frac{\Gamma(s-t)}{\Gamma(s)}=g_s(t)\,\frac{\Gamma(s_0-t)}{\Gamma(s_0)},\qquad
g_s(t)=
\begin{cases}
\displaystyle\prod_{r\in s+\Z,\ 0<r<s}\Bigl(1-\frac tr\Bigr)&\text{if }s>0,\\[12pt]
\displaystyle\prod_{r\in s+\Z,\ s\le r<0}\Bigl(1-\frac tr\Bigr)^{-1}&\text{if }s<0.
\end{cases}
\end{equation}
Thus $g_s$ is a rational function with rational coefficients and $g_s(0)=1$. We put
$h_s=-g_s'(0)$, so that $h_s=\sum_r 1/r$ for $s>0$, $h_s=-\sum_r1/r$ for $s<0$, and in both cases
$\psi(s)=\psi(s_0)+h_s$, that is,
\begin{equation}\label{eq:psi}
\xi_{s_0}-h_s=-\psi(s).
\end{equation}
Since $\Gamma(s-t)=\sum_n(-1)^n\Gamma^{(n)}(s)\,t^n/n!$, Lemma~\ref{lem:expansion} and
\eqref{eq:shift} give, for all $n\ge0$,
\begin{equation}\label{eq:coeff}
\frac{(-1)^n}{n!}\,\frac{\Gamma^{(n)}(s)}{\Gamma(s)}=[t^n]\;g_s(t)\,\sqrt{C_{s_0}(\rho_{s_0}t^2)}\;
\exp\Bigl(\xi_{s_0}\,t+\sum_{i\ge1}\frac{z_{s_0,2i+1}}{2i+1}\,t^{2i+1}\Bigr).
\end{equation}

\begin{lemma}\label{lem:psi}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\psi(s)\ne0$ for every $s\in\half\Z\setminus\Z_{\le0}$.
\item Let $s\ne s'$ be two elements of $\half\Z\setminus\Z_{\le0}$ with the same base point. Then
$h_s=h_{s'}$ if and only if $s$ and $s'$ are half-integers with $s+s'=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The function $\psi$ is strictly increasing on $(0,\infty)$, because $\psi'(x)=\zeta(2,x)>0$. We have
$\psi(1)=-\gamma<0$ and $\psi(\frac32)=2-\gamma-2\log 2>0$, since $\gamma<0.58$ and $\log2<0.70$.
Hence $\psi$ does not vanish at a positive integer or half-integer, and it takes distinct values at
distinct such points. The reflection formula $\psi(1-x)=\psi(x)+\pi\cot\pi x$ gives
$\psi(1-s)=\psi(s)$ for $s\in\half+\Z$. Both assertions follow, because $h_s=\psi(s)-\psi(s_0)$.
\end{proof}

\section{The parity theorem in axiomatic form}\label{sec:axiomatic}

\subsection{Setting and statement}\label{ss:setting}
Let $k$ be a field of characteristic zero. A \emph{parity datum} over $k$ consists of a power series
$C\in k[[w]]$ with $C(0)=C'(0)=1$ and of a family $(g_a)_{a\in I}$ of power series $g_a\in k[[t]]$
with $g_a(0)=1$. We put
\[
B(w)=\frac{C(w)-1}{w},\qquad h_a=-g_a'(0),\qquad D_a(u)=g_a(t)\,g_a(-t)\in k[[u]],
\]
so that $B(0)=D_a(0)=1$. Fix an integer $N\ge2$ and let
\[
A_N=k[T,Z_3,Z_5,\dots,Z_{2N-1}],\qquad R_N=A_N[X],\qquad \cF_N=\Frac(R_N).
\]
In $R_N[t]/(t^{2N+1})$ we define
\begin{equation}\label{eq:P}
P(t)=\sqrt{C(Tt^2)}\;\exp\Bigl(Xt+\sum_{i=1}^{N-1}\frac{Z_{2i+1}}{2i+1}\,t^{2i+1}\Bigr)
\end{equation}
and, for $a\in I$, we split $g_aP$ into its even and odd parts:
\begin{equation}\label{eq:EO}
g_a(t)\,P(t)=E_a(u)+t\,O_a(u),\qquad E_a=\sum_{i=0}^{N}E_{a,i}\,u^i,\qquad O_a=\sum_{i=0}^{N-1}O_{a,i}\,u^i .
\end{equation}
Thus $E_a$ is defined modulo $u^{N+1}$ and $O_a$ modulo $u^N$, with coefficients in $R_N$. We write
$x_a=X-h_a$ and call
\[
\bE_a=(E_{a,1},\dots,E_{a,N}),\qquad \bO_a=(O_{a,1},\dots,O_{a,N-1})
\]
the \emph{even} and the \emph{odd tuple at $a$}; the coefficients $E_{a,0}=1$ and $O_{a,0}=x_a$ are
not among their entries.

Let $\Omega$ be a field containing $k$. A homomorphism of $k$-algebras $\ev\colon R_N\to\Omega$ is
\emph{admissible} if it is injective on $A_N$ and if $\ev(x_a)\ne0$ for every $a\in I$. A tuple
$\bU$ of elements of $R_N$, or of any $k$-algebra on which a homomorphism $\ev$ to a field is
given, is \emph{$\ev$-dependent} if $\ev(F(\bU))=0$ for some nonzero polynomial $F$ with
coefficients in $k$.

\begin{theorem}\label{thm:abstract}
Let $\ev$ be admissible, let $a,b\in I$, and let $\bU$ be the even or the odd tuple at $a$ and
$\bV$ the even or the odd tuple at $b$, with $\bU\ne\bV$. Assume that
\begin{enumerate}[label=\textup{(\Roman*)},leftmargin=2.6em]
\item if $\bU$ and $\bV$ are both odd, then $h_a\ne h_b$ and $[w^i]\sqrt{C}\ne0$ for $1\le i\le N-1$;
\item if $\bU$ and $\bV$ have different parities, then $[w^i]\,C\ne0$ for $1\le i\le N$;
\item if $\bU$ and $\bV$ are both even, then $h_a\ne h_b$ and $[w^i]\sqrt{B}\ne0$ for $0\le i\le N-1$.
\end{enumerate}
Then $\bU$ and $\bV$ are not both $\ev$-dependent.
\end{theorem}

For $k=\Qbar$, $C=C_1$, $I=\Z_{\ge1}$, $g_a=\prod_{\ell=1}^{a-1}(1-t/\ell)$ and the evaluation
$X\mapsto\gamma$, $T\mapsto\zeta(2)$, $Z_j\mapsto\zeta(j)$, this is \cite[Theorem~1.2]{FB}: the
evaluation is admissible under \hypZ, and conditions (I)--(III) hold by \cite[Lemmas 2.1 and
4.7]{FB}. The proof given in the rest of this section is the proof of \cite[\sect4]{FB}. We go through
it in order to make clear that it uses nothing else about $C$ and the $g_a$.

\subsection{Coordinates}

\begin{lemma}[Reflection identity]\label{lem:reflection}
For every $a\in I$ we have $E_{a,0}=1$, $O_{a,0}=x_a$ and
\begin{equation}\label{eq:reflection}
E_a^2-u\,O_a^2=D_a(u)\,C(Tu)\pmod{u^{N+1}}.
\end{equation}
In particular $T=2E_{a,1}-x_a^2-[u]D_a$.
\end{lemma}

\begin{proof}
The coefficients of $1$ and $t$ in $g_aP$ are $1$ and $X+g_a'(0)=x_a$. Multiplying \eqref{eq:EO}
by its image under $t\mapsto-t$ gives $E_a^2-uO_a^2=g_a(t)g_a(-t)\,P(t)P(-t)$, and
$P(t)P(-t)=C(Tt^2)$ by \eqref{eq:P}. Comparing the coefficients of $u$ and using $C'(0)=1$ gives the
formula for $T$.
\end{proof}

\begin{lemma}[Two coordinate systems]\label{lem:coordinates}
For every $a\in I$,
\[
R_N=k[X,T,\bO_a],\qquad R_N[x_a^{-1}]=k[x_a^{\pm1},\bE_a],
\]
and in both cases the $N+1$ displayed generators are algebraically independent over $k$.
\end{lemma}

\begin{proof}
Expand $g_aP=g_a(t)\sqrt{C(Tt^2)}\,e^{Xt}\prod_{i=1}^{N-1}\exp\bigl(Z_{2i+1}t^{2i+1}/(2i+1)\bigr)$. The
variable $Z_{2i+1}$ does not occur in the coefficients of $t^n$ for $n\le 2i$; it occurs in the
coefficient of $t^{2i+1}$ only through the term $Z_{2i+1}/(2i+1)$, and in that of $t^{2i+2}$ only
through $x_aZ_{2i+1}/(2i+1)$, because the coefficients of $1$ and $t$ in the remaining factors are
$1$ and $x_a$. Hence
\[
O_{a,i}=\frac{Z_{2i+1}}{2i+1}+U_{a,i}\quad(1\le i\le N-1),\qquad
E_{a,i}=\frac{x_a\,Z_{2i-1}}{2i-1}+W_{a,i}\quad(2\le i\le N),
\]
with $U_{a,i}\in k[X,T,Z_3,\dots,Z_{2i-1}]$ and $W_{a,i}\in k[X,T,Z_3,\dots,Z_{2i-3}]$. Solving
successively for $Z_3,Z_5,\dots$ proves the first equality. For the second we recover $X=x_a+h_a$,
then $T$ from Lemma~\ref{lem:reflection}, and then $Z_3,Z_5,\dots$, which is possible once $x_a$ is
inverted. In both cases the $N+1$ generators generate the field $\cF_N$, of transcendence degree
$N+1$ over $k$, so they are algebraically independent.
\end{proof}

\begin{lemma}[Associates]\label{lem:associates}
Let $A$ be a factorial domain, $R=A[X]$, and let $\ev\colon R\to\Omega$ be a ring homomorphism to a
field which is injective on $A$. Let $f\in R$ with $\ev(f)\ne0$ and $S=R[f^{-1}]$, so that $\ev$
extends to $S$. Then any two irreducible elements of $S$ that evaluate to zero are associates in
$S$.
\end{lemma}

\begin{proof}
Let $K=\Frac(A)$. As $\ev$ is injective on $A$, it extends to a homomorphism $K[X]\to\Omega$. If its
kernel is zero there is nothing to prove. Otherwise the kernel is generated by an irreducible
polynomial, which after scaling is a primitive polynomial $\Lambda\in A[X]$. By Gauss's lemma
$\Lambda K[X]\cap R=\Lambda R$. Hence the kernel of $\ev$ on $R$ is $\Lambda R$, and its kernel on
$S$ is $\Lambda S$. If $q\in S$ is irreducible and $\ev(q)=0$, then $q=\Lambda\varepsilon$ with
$\varepsilon\in S$; since $\ev(\Lambda)=0$, the element $\Lambda$ is not a unit of $S$, so
$\varepsilon$ is a unit.
\end{proof}

\begin{lemma}[Unit identity]\label{lem:unit}
Let $\ev$ be admissible, and let $\bU$ and $\bV$ be the even or odd tuples at $a$ and at $b$. If
both are $\ev$-dependent, there are irreducible polynomials $F$ and $G$ over $k$ such that $F(\bU)$
and $G(\bV)$ evaluate to zero and
\begin{equation}\label{eq:unit}
F(\bU)=c\,x_a^{\alpha}\,x_b^{\beta}\,G(\bV),\qquad c\in k^\times,\ \alpha,\beta\in\Z.
\end{equation}
\end{lemma}

\begin{proof}
A nonzero polynomial relation satisfied by $\ev(\bU)$ has an irreducible factor $F$ with
$\ev(F(\bU))=0$, because $\Omega$ is a field; similarly we obtain $G$. By
Lemma~\ref{lem:coordinates}, $F(\bU)$ is a prime element of $R_N$ if $\bU=\bO_a$, and of
$R_N[x_a^{-1}]$ if $\bU=\bE_a$: an irreducible polynomial in some of the variables of a polynomial
or Laurent polynomial ring remains prime in that ring. The same holds for $G(\bV)$. Let
$S=R_N[x_a^{-1},x_b^{-1}]$, to which $\ev$ extends. Under this further localisation a prime element
stays prime or becomes a unit, and a unit of $S$ does not evaluate to zero. Hence $F(\bU)$ and
$G(\bV)$ are irreducible elements of $S$ that evaluate to zero, and they are associates by
Lemma~\ref{lem:associates}, applied with $A=A_N$ and $f=x_ax_b$. Finally, $R_N$ is factorial and
$x_a$, $x_b$ are irreducible, so the units of $S$ are the elements $c\,x_a^{\alpha}x_b^{\beta}$.
\end{proof}

\subsection{Two derivations}\label{ss:derivations}
For $a,b\in I$ write $g_b/g_a=p_{ab}(u)+t\,q_{ab}(u)$ with $p_{ab},q_{ab}\in k[[u]]$. Then
$p_{ab}(0)=1$, $q_{ab}(0)=h_a-h_b$, and \eqref{eq:EO} gives
\begin{equation}\label{eq:transfer}
E_b=p_{ab}\,E_a+u\,q_{ab}\,O_a,\qquad O_b=q_{ab}\,E_a+p_{ab}\,O_a .
\end{equation}
Derivations of $\cF_N$ act coefficientwise on truncated power series in $u$. By
Lemma~\ref{lem:coordinates} we may define
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=4pt]
\item $\delta_a$, the derivation $\partial/\partial T$ of $\cF_N=k(X,T,\bO_a)$, which kills $X$ and the
entries of $\bO_a$;
\item $\partial_a$, the derivation $\partial/\partial x_a$ of $\cF_N=k(x_a,\bE_a)$, which kills the
entries of $\bE_a$ and satisfies $\partial_aX=1$.
\end{itemize}

\begin{lemma}\label{lem:derivatives}
For all $a,b\in I$,
\begin{align}
\delta_aE_b&=\frac{p_{ab}\,D_a\,u\,C'(Tu)}{2E_a}\pmod{u^{N+1}},&
\delta_aO_b&=\frac{q_{ab}\,D_a\,u\,C'(Tu)}{2E_a}\pmod{u^{N}},\label{eq:delta}\\
\partial_aE_b&=u\,q_{ab}\,\frac{x_a\,D_a\,C'(Tu)}{O_a}\pmod{u^{N+1}}.\label{eq:partial}
\end{align}
\end{lemma}

\begin{proof}
Since $\delta_aO_a=0$ and $\delta_aT=1$, applying $\delta_a$ to \eqref{eq:reflection} gives
$2E_a\,\delta_aE_a=D_a\,u\,C'(Tu)$; the series $E_a$ is invertible because $E_{a,0}=1$. Now
\eqref{eq:delta} follows by applying $\delta_a$ to \eqref{eq:transfer}. Next,
Lemma~\ref{lem:reflection} gives $\partial_aT=-2x_a$. Applying $\partial_a$ to \eqref{eq:reflection}
and dividing by $-2u$ gives $O_a\,\partial_aO_a=x_a\,D_a\,C'(Tu)$ modulo $u^N$; the series $O_a$ is
invertible because $O_{a,0}=x_a\ne0$. As $\partial_aE_a=0$, \eqref{eq:transfer} gives
$\partial_aE_b=u\,q_{ab}\,\partial_aO_a$.
\end{proof}

\subsection{Degrees and limits}\label{ss:limits}
Let $L$ be a field and $Y$ an indeterminate. For a nonzero $f\in L(Y)$ let $\deg_Yf$ be the degree
of its numerator minus the degree of its denominator, and put $\deg_Y0=-\infty$. Then
$\deg_Y(fg)=\deg_Yf+\deg_Yg$, and $\deg_Y(f+g)\le\max(\deg_Yf,\deg_Yg)$ with equality if the two
degrees are different. The elements with $\deg_Yf\le0$ form a ring $L(Y)_{\le0}$; each of them has
a limit $\lim f\in L$ as $Y\to\infty$, namely its value at $1/Y=0$. The map $\lim$ is a ring
homomorphism, and $\lim f\ne0$ exactly when $\deg_Yf=0$. Limits of truncated power series in an
auxiliary variable $v$ with coefficients in $L(Y)_{\le0}$ are taken coefficientwise. We use two
elementary facts. First, such a series whose constant term has a nonzero limit has an inverse with
coefficients in $L(Y)_{\le0}$, and the limit of the inverse is the inverse of the limit. Second, let
$H$ be a series over $L(Y)$ whose constant term lies in $L(Y)_{\le0}$ and has a nonzero limit; if
$H^2$ has coefficients in $L(Y)_{\le0}$, then so has $H$, and $(\lim H)^2=\lim(H^2)$. Indeed, the
coefficients of $H$ are obtained recursively from those of $H^2$, each step being a division by
twice the constant term of $H$.

For a truncated series $H(u)=\sum_iH_iu^i$ over $L(Y)$ and an integer $e\ge1$ we write
$H(v/Y^e)=\sum_iH_iY^{-ei}v^i$; this substitution is compatible with sums and products. Let $d$ be
an integer such that $Y^dH(v/Y^e)$ has coefficients in $L(Y)_{\le0}$. Then
\begin{equation}\label{eq:degree}
\text{the coefficient of $v^i$ in $\lim Y^dH(v/Y^e)$ is nonzero if and only if }\deg_YH_i=ei-d.
\end{equation}

\begin{lemma}[Limits]\label{lem:limits}
Let $a,b\in I$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item View $\cF_N$ as $L(T)$ with $L=k(X,\bO_b)$. As $T\to\infty$,
\[
E_b(v/T)\to\sqrt{C(v)},\qquad E_a(v/T)\to\sqrt{C(v)},\qquad
T\,(\delta_aO_b)(v/T)\to(h_a-h_b)\,v\,\frac{d}{dv}\sqrt{C(v)} .
\]
In particular $\deg_TE_{b,i}=i$ for every $i\in\{1,\dots,N\}$ with $[w^i]\sqrt C\ne0$.
\item View $\cF_N$ as $L(X)$ with $L=k(\bE_b)$. As $X\to\infty$,
\begin{gather*}
\frac{T}{X^2}\to-1,\qquad E_b(v/X^2)\to1,\qquad E_a(v/X^2)\to1,\\
\frac{O_b(v/X^2)}{X}\to\sqrt{B(-v)},\qquad \frac{O_a(v/X^2)}{X}\to\sqrt{B(-v)},\\
X^2\,(\delta_aE_b)(v/X^2)\to\tfrac12\,v\,C'(-v),\qquad
X^2\,(\partial_aE_b)(v/X^2)\to(h_a-h_b)\,\frac{v\,C'(-v)}{\sqrt{B(-v)}} .
\end{gather*}
In particular $\deg_XO_{b,j}=2j+1$ for every $j\in\{0,\dots,N-1\}$ with $[w^j]\sqrt B\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The coefficients of $O_b$, including $O_{b,0}=x_b$, lie in $L$. Hence $O_b(v/T)$ has
coefficients in $L(T)_{\le0}$, $(v/T)\,O_b(v/T)^2\to0$, and $D_b(v/T)\to1$. By
\eqref{eq:reflection} at $b$,
\[
E_b(v/T)^2=D_b(v/T)\,C(v)+(v/T)\,O_b(v/T)^2\longrightarrow C(v).
\]
As $E_{b,0}=1$, the second fact above shows that $E_b(v/T)\to\sqrt{C(v)}$. By \eqref{eq:transfer}
with the roles of $a$ and $b$ exchanged,
$E_a(v/T)=p_{ba}(v/T)\,E_b(v/T)+(v/T)\,q_{ba}(v/T)\,O_b(v/T)$ has the same limit. By
\eqref{eq:delta},
\[
T\,(\delta_aO_b)(v/T)=\frac{q_{ab}(v/T)\,D_a(v/T)\,v\,C'(v)}{2E_a(v/T)}\longrightarrow
\frac{q_{ab}(0)\,v\,C'(v)}{2\sqrt{C(v)}}=(h_a-h_b)\,v\,\frac{d}{dv}\sqrt{C(v)} .
\]
The last assertion follows from the first limit and \eqref{eq:degree} with $d=0$, $e=1$.

(b) The entries of $\bE_b$ lie in $L$ and $x_b=X-h_b$. Hence $E_b(v/X^2)\to1$, and $T/X^2\to-1$ by
Lemma~\ref{lem:reflection} at $b$. Let $C(Tv/X^2)$ denote the series $C(Tu)$ after the
substitution $u=v/X^2$; then $C(Tv/X^2)\to C(-v)$ and likewise $C'(Tv/X^2)\to C'(-v)$. Put
$H(v)=O_b(v/X^2)/X$. By \eqref{eq:reflection} at $b$,
\[
v\,H(v)^2=E_b(v/X^2)^2-D_b(v/X^2)\,C(Tv/X^2)\longrightarrow 1-C(-v)=v\,B(-v).
\]
The constant term $x_b/X$ of $H$ tends to one, so $H\to\sqrt{B(-v)}$ by the second fact above. By
\eqref{eq:transfer} with $a$ and $b$ exchanged,
\[
E_a(v/X^2)=p_{ba}\,E_b+\frac vX\,q_{ba}\,H\to1,\qquad
\frac{O_a(v/X^2)}{X}=q_{ba}\,\frac{E_b}{X}+p_{ba}\,H\to\sqrt{B(-v)},
\]
where all series on the right are evaluated at $v/X^2$. Finally \eqref{eq:delta} and
\eqref{eq:partial} give, with the same convention,
\begin{align*}
X^2(\delta_aE_b)(v/X^2)&=\frac{p_{ab}\,D_a\,v\,C'(Tv/X^2)}{2E_a},\\
X^2(\partial_aE_b)(v/X^2)&=v\,q_{ab}\,\frac{(x_a/X)\,D_a\,C'(Tv/X^2)}{O_a/X},
\end{align*}
and the stated limits follow. The last assertion follows from \eqref{eq:degree} with $d=-1$,
$e=2$, since the coefficient of $v^j$ in $\sqrt{B(-v)}$ is $(-1)^j[w^j]\sqrt B$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:abstract}}
Suppose that $\bU$ and $\bV$ are both $\ev$-dependent. Exchanging them if necessary, we are in one
of the cases
\[
\text{(I)}\ \ \bU=\bO_a,\ \bV=\bO_b;\qquad\text{(II)}\ \ \bU=\bO_a,\ \bV=\bE_b;\qquad
\text{(III)}\ \ \bU=\bE_a,\ \bV=\bE_b .
\]
Let $F$, $G$, $c$, $\alpha$, $\beta$ be as in Lemma~\ref{lem:unit}, and write $G_i$ for the partial
derivative of $G$ with respect to its $i$th variable.

\emph{Cases} (I) \emph{and} (II). The derivation $\delta_a$ kills $X$ and the entries of $\bO_a$,
hence $F(\bU)$, $x_a$ and $x_b$. Applied to \eqref{eq:unit} it gives
\begin{equation}\label{eq:sum}
\sum_iG_i(\bV)\,\delta_aV_i=0.
\end{equation}
In case (I) we view $\cF_N$ as $L(T)$ with $L=k(X,\bO_b)$. The coefficient of $v^i$ in
$(h_a-h_b)\,v\frac{d}{dv}\sqrt{C(v)}$ is $(h_a-h_b)\,i\,[w^i]\sqrt C$, which is nonzero for
$1\le i\le N-1$ by assumption. By Lemma~\ref{lem:limits}(a) and \eqref{eq:degree},
$\deg_T\delta_aO_{b,i}=i-1$ for these $i$. The elements $G_i(\bO_b)$ lie in $L$. If one of them
were nonzero, and $i_0$ were the largest such index, the term of index $i_0$ in \eqref{eq:sum}
would have degree $i_0-1$ in $T$ and all other terms smaller degree, which is absurd. Hence
$G_i(\bO_b)=0$ for all $i$. In case (II) we view $\cF_N$ as $L(X)$ with $L=k(\bE_b)$. The
coefficient of $v^i$ in $\frac12vC'(-v)$ is $\frac12(-1)^{i-1}\,i\,[w^i]C\ne0$ for $1\le i\le N$,
so $\deg_X\delta_aE_{b,i}=2i-2$ by Lemma~\ref{lem:limits}(b), and the same argument gives
$G_i(\bE_b)=0$ for all $i$.

\emph{Case} (III). The derivation $\partial_a$ kills the entries of $\bE_a$, and
$\partial_ax_a=\partial_ax_b=1$. Applied to \eqref{eq:unit} it gives
\[
\sum_{i=1}^NG_i(\bE_b)\,\partial_aE_{b,i}=-\Bigl(\frac{\alpha}{x_a}+\frac{\beta}{x_b}\Bigr)G(\bE_b).
\]
View $\cF_N$ as $L(X)$ with $L=k(\bE_b)$. The right-hand side has negative degree in $X$ or is
zero, since $G(\bE_b)\in L$. From $C=1+wB$ we get $C'=B+wB'$, hence
$C'/\sqrt B=(1+2w\frac{d}{dw})\sqrt B$, and the coefficient of $v^i$ in
$(h_a-h_b)\,vC'(-v)/\sqrt{B(-v)}$ is $(h_a-h_b)(-1)^{i-1}(2i-1)\,[w^{i-1}]\sqrt B\ne0$ for
$1\le i\le N$. By Lemma~\ref{lem:limits}(b), $\deg_X\partial_aE_{b,i}=2i-2\ge0$. If some
$G_i(\bE_b)$ were nonzero, the left-hand side would have degree $2i_0-2\ge0$, where $i_0$ is the
largest such index. Hence $G_i(\bE_b)=0$ for all $i$.

In all cases $G_i(\bV)=0$ for every $i$. The entries of $\bV$ are algebraically independent over
$k$ (Lemma~\ref{lem:coordinates}), so all partial derivatives of $G$ vanish, and $G$ is constant
because the characteristic is zero. This contradicts the irreducibility of $G$. \qed

\section{The secant series and the half-integers}\label{sec:half}

\begin{lemma}[The secant series]\label{lem:secant}
Let $C=C_{1/2}=1/\cos\sqrt{2w}$ and $B=(C-1)/w$. Then
\begin{align*}
\log C(w)&=\sum_{j\ge1}\frac{2^j\,(4^j-1)\,\zeta(2j)}{j\,\pi^{2j}}\,w^j,&
\log B(w)&=\sum_{j\ge1}\frac{2^j\,(4^j-1-2\cdot4^{-j})\,\zeta(2j)}{j\,\pi^{2j}}\,w^j .
\end{align*}
Consequently the series $C$, $\sqrt C$, $B$ and $\sqrt B$ have rational, strictly positive
coefficients.
\end{lemma}

\begin{proof}
Put $w=x^2/2$, so that $C=1/\cos x$. The product formulas
$\cos x=\prod_{m\ge0}\bigl(1-4x^2/((2m+1)^2\pi^2)\bigr)$ and
$\sin y=y\prod_{m\ge1}\bigl(1-y^2/(m^2\pi^2)\bigr)$ \cite[\sect4.22]{DLMF} give
\[
\log\frac1{\cos x}=\sum_{j\ge1}\frac{(4^j-1)\,\zeta(2j)}{j\,\pi^{2j}}\,x^{2j},\qquad
\log\frac{\sin y}{y}=-\sum_{j\ge1}\frac{\zeta(2j)}{j\,\pi^{2j}}\,y^{2j},
\]
because $\sum_{m\ge0}(2m+1)^{-2j}=(1-4^{-j})\zeta(2j)$. The first formula is the expansion of
$\log C$. Moreover
\[
B=\frac{2\,(1-\cos x)}{x^2\cos x}=\frac{1}{\cos x}\Bigl(\frac{\sin(x/2)}{x/2}\Bigr)^{2},
\]
so that $\log B=\log(1/\cos x)+2\log\bigl(\sin(x/2)/(x/2)\bigr)$, which is the second formula. Both
logarithms have positive coefficients in every positive degree, since $4^j-1-2\cdot4^{-j}>0$ for
$j\ge1$, and this property is preserved by halving and by exponentiation. The coefficients are
rational because $C\in\Q[[w]]$.
\end{proof}

\begin{theorem}\label{thm:halfgeneral}
Assume \hypZ. Let $s,s'\in\half+\Z$, and let $\mathcal U$ be one of the families $\cE_s$, $\cO_s$
and $\mathcal V$ one of the families $\cE_{s'}$, $\cO_{s'}$, with $\mathcal U\ne\mathcal V$. If
$\mathcal U$ and $\mathcal V$ have the same parity, assume that $s+s'\ne1$. Then $\mathcal U$ and
$\mathcal V$ are not both algebraically dependent.
\end{theorem}

\begin{proof}
Suppose that both are dependent, and fix $N\ge2$ such that each of them satisfies a nonzero
polynomial relation involving only derivatives of order at most $2N$. Consider the parity datum
over $k=\Qbar$ formed by $C=C_{1/2}$ and the series $g_s$ of \eqref{eq:shift}, $s\in\half+\Z$, and
the evaluation $\ev\colon R_N\to\mathbb C$ with
\[
\ev(X)=\xi_{1/2}=\gamma+2\log 2,\qquad\ev(T)=\rho_{1/2}=\pi^2/2,\qquad\ev(Z_j)=z_{1/2,j}=(2^j-1)\,\zeta(j).
\]
A nonzero element of $A_N$ becomes, after the substitution $T=Y^2/2$, $Z_j=(2^j-1)Z_j'$, a nonzero
polynomial in $Y,Z_3',\dots,Z_{2N-1}'$, and its image under $\ev$ is the value of this polynomial
at $(\pi,\zeta(3),\dots,\zeta(2N-1))$, which is nonzero by \hypZ. Moreover
$\ev(x_s)=\xi_{1/2}-h_s=-\psi(s)\ne0$ by \eqref{eq:psi} and Lemma~\ref{lem:psi}(i). So $\ev$ is
admissible. The terms with $2i+1>2N$ in \eqref{eq:coeff} do not contribute to the coefficients of $t^n$ for
$n\le2N$, so \eqref{eq:coeff} gives
\[
\ev\bigl([t^n]\,g_s(t)P(t)\bigr)=\frac{(-1)^n}{n!}\,\frac{\Gamma^{(n)}(s)}{\Gamma(s)}\qquad(0\le n\le2N).
\]
Up to nonzero rational factors, the members of $\cE_s$ and $\cO_s$ of order at most $2N$ are
therefore the values under $\ev$ of the entries of $\bE_s$ and $\bO_s$. Thus the tuples $\bU$ at
$s$ and $\bV$ at $s'$ that correspond to $\mathcal U$ and $\mathcal V$ are both $\ev$-dependent.
This contradicts Theorem~\ref{thm:abstract}: the nonvanishing conditions in (I)--(III) hold by
Lemma~\ref{lem:secant}, and if $\bU$ and $\bV$ have the same parity, then $s\ne s'$ and
$s+s'\ne1$, so $h_s\ne h_{s'}$ by Lemma~\ref{lem:psi}(ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:half}]
Two positive half-integers never add up to one unless both are equal to $\half$, in which case two
distinct families have different parities. So the theorem is a special case of
Theorem~\ref{thm:halfgeneral}.
\end{proof}

\section{Integers against half-integers}\label{sec:joint}

Let $\cK\subset\mathbb C$ be the field generated over $k=\Qbar$ by the numbers
$\pi,\zeta(3),\zeta(5),\dots$

\begin{lemma}\label{lem:xi}
Assume \hypZ. Let $s$ be a positive integer or an element of $\half+\Z$, and let $s_0$ be its base
point. If one of the families $\cE_s$, $\cO_s$ is algebraically dependent, then $\xi_{s_0}$ is
algebraic over $\cK$. In other words, $\gamma$ is algebraic over $\cK$ if $s$ is an integer, and
$\gamma+2\log 2$ is algebraic over $\cK$ if $s$ is a half-integer.
\end{lemma}

\begin{proof}
Fix $N\ge2$ such that the family satisfies a nonzero polynomial relation involving only derivatives
of order at most $2N$. If $s_0=\half$ we use the parity datum and the evaluation $\ev$ of the proof
of Theorem~\ref{thm:halfgeneral}. If $s_0=1$ we use the datum formed by $C_1$ and the series $g_a$
of \eqref{eq:shift}, $a\in\Z_{\ge1}$, with the evaluation $\ev(X)=\gamma$, $\ev(T)=\zeta(2)$,
$\ev(Z_j)=\zeta(j)$; as in that proof, with the substitution $T=Y^2/6$, it is injective on $A_N$
by \hypZ, and \eqref{eq:coeff} shows that the members of order at most $2N$ of $\cE_s$ and $\cO_s$
are, up to nonzero rational factors, the values under $\ev$ of the entries of $\bE_s$ and $\bO_s$.
In both cases $\ev$ maps $A_N$ into $\cK$ and $X$ to $\xi_{s_0}$.

Let $\bU\in\{\bE_s,\bO_s\}$ be the tuple that corresponds to the dependent family. Then
$\ev(F(\bU))=0$ for some nonzero polynomial $F$ over $k$. The entries of $\bU$ are algebraically
independent over $k$ by Lemma~\ref{lem:coordinates}, so $F(\bU)$ is a nonzero element of
$R_N=A_N[X]$; write $F(\bU)=\sum_ic_iX^i$ with $c_i\in A_N$. As $\ev$ is injective on $A_N$, the
polynomial $\sum_i\ev(c_i)\,Y^i\in\cK[Y]$ is nonzero, and it vanishes at $Y=\xi_{s_0}$.
\end{proof}

\begin{proposition}\label{thm:cross}
Assume \hypZZ. Let $s$ be a positive integer and $s'\in\half+\Z$. Then a family at $s$ and a family
at $s'$, each of either parity, are not both algebraically dependent.
\end{proposition}

\begin{proof}
Statement \hypZZ{} implies \hypZ. If both families were dependent, the numbers $\gamma$ and
$\gamma+2\log 2$ would be algebraic over $\cK$ by Lemma~\ref{lem:xi}, and so would be $\log 2$. As
$\cK$ is an algebraic extension of $\Q(\pi,\zeta(3),\zeta(5),\dots)$, this contradicts \hypZZ.
\end{proof}

The remark that, under \hypZZ, at most one of the numbers $\gamma$ and $\gamma+2\log 2$ is algebraic
over $\cK$ is also the first step in the proof of the joint linear statement of
\cite[Theorem~1.2]{Su}.

\begin{proof}[Proof of Corollary~\ref{thm:joint}]
Consider two distinct families. If both are attached to integers, they are not both dependent by
\cite[Theorem~1.2]{FB}, since \hypZZ{} implies \hypZ{} and the families of \cite{FB} differ from ours
by rational factors. If both are attached to half-integers we apply Theorem~\ref{thm:half}, and
otherwise Proposition~\ref{thm:cross}.
\end{proof}

\begin{remark}[Single values]\label{rem:values}
Under \hypZZ{} there is at most one pair $(s,n)$, with $s$ a positive integer or half-integer and
$n\ge2$, such that $\Gamma^{(n)}(s)$ or $\Gamma^{(n)}(s)/\Gamma(s)$ is an algebraic number. Under
\hypZ{} alone the same holds for the pairs with $s$ an integer, and for the pairs with $s$ a
half-integer. This is due to Sun: for the numbers $\Gamma^{(n)}(s)$ it is \cite[Theorem~1.1]{Su},
and the proof given there applies to the quotients as well. Indeed, let $s_0$ be the base point of
$s$ and suppose that $\Gamma^{(n)}(s)=c\,\Gamma(s)$ with $c\in\Qbar$. Comparing the coefficients of
$t^n$ in \eqref{eq:shift} we get
\[
\sum_{j=0}^{n-1}\frac{(-1)^{n-j}\,[t^j]g_s}{(n-j)!}\;\Gamma^{(n-j)}(s_0)
+\Bigl([t^n]g_s-\frac{(-1)^n\,c}{n!}\Bigr)\,\Gamma(s_0)=0 .
\]
This is a linear relation with algebraic coefficients among $\Gamma(s_0)\in\{1,\sqrt\pi\}$ and the
derivatives of $\Gamma$ at $s_0$, in which $\Gamma^{(n)}(s_0)$ and $\Gamma^{(n-1)}(s_0)$ have the
coefficients $(-1)^n/n!$ and $(-1)^n\,h_s/(n-1)!$. If $\Gamma^{(n)}(s)$ itself is algebraic one
obtains in the same way a relation with the same two coefficients, up to a common nonzero rational
factor. Two distinct pairs give linearly independent relations: if the base points differ, each
relation involves a derivative at its own base point only; if the base points agree and the orders
differ, consider the derivative of highest order; and if also the orders agree, use that
$h_s\ne h_{s'}$ for distinct positive $s,s'$ with the same base point (Lemma~\ref{lem:psi}) and
that $n-1\ge1$. This contradicts \cite[Theorem~1.2]{Su}, by which these relations form a space of
dimension at most one, at each base point under \hypZ{} and at both together under \hypZZ.
\end{remark}

\section{Complements}\label{sec:complements}

\subsection{The pairs \texorpdfstring{$\{s,1-s\}$}{(s, 1-s)}}

\begin{proposition}\label{prop:reflection}
Let $s\ge\frac32$ be a half-integer and $D_s(u)=\prod_{r\in\frac12+\Z,\ 0<r<s}(1-u/r^2)\in\Q[u]$. Then
\begin{equation}\label{eq:pair}
\frac{\Gamma(s-t)}{\Gamma(s)}=D_s(t^2)\;\frac{\Gamma(1-s-t)}{\Gamma(1-s)} .
\end{equation}
Consequently:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item for every $n\ge1$, the first $n$ members of $\cE_s$ and the first $n$ members of $\cE_{1-s}$
generate the same field; in particular $\cE_s$ is algebraically dependent if and only if
$\cE_{1-s}$ is;
\item every member of $\cO_s$ of order greater than $2s$ is a $\Q$-linear combination of members
of $\cO_{1-s}$.
\end{enumerate}
\end{proposition}

\begin{proof}
By \eqref{eq:shift}, $g_s(t)=\prod_{0<r<s}(1-t/r)$ and $g_{1-s}(t)=\prod_{0<r<s}(1+t/r)^{-1}$, the
products being over $r\in\half+\Z$. Hence $g_s(t)=D_s(t^2)\,g_{1-s}(t)$, and \eqref{eq:pair}
follows from \eqref{eq:shift}. Taking even and odd parts in \eqref{eq:pair}, we see that the
generating series of the numbers $\Gamma^{(2n)}(s)/((2n)!\,\Gamma(s))$, $n\ge0$, is $D_s(u)$ times
the corresponding series at $1-s$, and the same holds for the numbers
$\Gamma^{(2n+1)}(s)/((2n+1)!\,\Gamma(s))$. Assertion (i) follows because $D_s(0)=1$ and both even
series have constant term one. For (ii), note that $D_s$ has degree $a=s-\half$, so that for $n>a$
the coefficient of $u^n$ in the odd series at $s$ involves only the coefficients of
$u^{n-a},\dots,u^n$ of the odd series at $1-s$, and $n-a\ge1$.
\end{proof}

By (i), nothing is lost in Theorem~\ref{thm:halfgeneral} by excluding the pairs
$\{\cE_s,\cE_{1-s}\}$. By (ii), a polynomial relation among the members of $\cO_s$ of order greater
than $2s$ is also a relation among members of $\cO_{1-s}$. An argument of the present type, which
is insensitive to the arithmetic nature of $\gamma$, can therefore not show that $\cO_s$ and
$\cO_{1-s}$ are not both dependent. The simplest instance of (ii) is
\[
\frac{\Gamma^{(5)}(\frac32)}{5!\;\Gamma(\frac32)}=
\frac{\Gamma^{(5)}(-\half)}{5!\;\Gamma(-\half)}-4\,\frac{\Gamma^{(3)}(-\half)}{3!\;\Gamma(-\half)} .
\]

\subsection{Normalisation}

\begin{remark}[Unnormalised families]\label{rem:unnormalised}
Let $s$ be a half-integer. The unnormalised derivatives $\Gamma^{(n)}(s)$ are the values of the
polynomials $y\,[t^n](g_sP)$, up to rational factors, where $y$ is a new variable with $y^4=2T$,
evaluated at $\sqrt\pi$. In the ring $k[X,y,Z_3,\dots]$ the tuple $y\,\bO_s$ is still part of a
coordinate system after inverting $y$, but the tuple $y\,\bE_s$ is not: its first entry
$y\,E_{s,1}=\frac12\,y\,(\frac12y^4+x_s^2+[u]D_s)$ is a polynomial in $x_s$ and $y$ alone which is
not a coordinate. For this reason the first step of the proof, Lemma~\ref{lem:unit}, is not
available in the same form, and we do not know whether Theorem~\ref{thm:half} and
Corollary~\ref{thm:joint} hold for the unnormalised families. For single values the normalisation
is irrelevant, see Remark~\ref{rem:values}.
\end{remark}

\begin{remark}[Linear relations and normalisation]\label{rem:linear}
Under \hypZZ, Sun \cite[Theorem~1.2]{Su} proves that the linear relations with algebraic
coefficients among $1$, $\sqrt\pi$ and the numbers $\Gamma^{(n)}(1)$, $\Gamma^{(n)}(\half)$, $n\ge1$,
form a space of dimension at most one. The analogous statement for the normalised numbers
$1$, $\Gamma^{(n)}(1)$, $\Gamma^{(n)}(\half)/\Gamma(\half)$ would imply that
$\gamma-(1+\sqrt3)\log 2$ is transcendental, so it is out of reach of the present methods. Indeed,
with $\theta=\gamma+2\log2$,
\[
\frac{\Gamma''(\half)}{\Gamma(\half)}-3\,\Gamma''(1)=\theta^2-3\gamma^2
=-2\,\bigl(\gamma-(1+\sqrt3)\log 2\bigr)\bigl(\gamma-(1-\sqrt3)\log 2\bigr).
\]
If $\gamma-(1+\sqrt3)\log 2$ were an algebraic number $c$, this identity would become a linear
relation among $1$, $\Gamma'(1)$, $\Gamma''(1)$, $\Gamma'(\half)/\Gamma(\half)$ and
$\Gamma''(\half)/\Gamma(\half)$, independent of the relation
$\gamma-(1+\sqrt3)\log2=c$ among $1$, $\Gamma'(1)$ and $\Gamma'(\half)/\Gamma(\half)$. This scenario
contradicts neither \cite{Su}, where the factor $\sqrt\pi$ separates the two lattices, nor
Corollary~\ref{thm:joint}: under \hypZZ{} it implies that neither $\gamma$ nor $\gamma+2\log 2$ is
algebraic over the field $\cK$ of Section~\ref{sec:joint}, so that no family is dependent, by
Lemma~\ref{lem:xi}.
\end{remark}

\subsection{Other denominators}
For an integer $M\ge2$ the multiplication formula of Gauss \cite[\sect5.5]{DLMF} gives, for
$|t|<1/M$,
\begin{equation}\label{eq:gauss}
\Phi_M(t):=\prod_{a=1}^{M-1}\frac{\Gamma(\frac aM-t)}{\Gamma(\frac aM)}=M^{Mt}\,\frac{\Gamma(1-Mt)}{\Gamma(1-t)}
=\exp\Bigl(\xi_M\,t+\sum_{j\ge2}\frac{(M^j-1)\,\zeta(j)}{j}\,t^j\Bigr),
\end{equation}
with $\xi_M=(M-1)\gamma+M\log M$; the last equality follows from \eqref{eq:one}. For $M=2$ this is
\eqref{eq:half}. Let $\phi_{M,n}=[t^n]\Phi_M$.

\begin{proposition}\label{prop:denominators}
Assume \hypZ. For every integer $M\ge2$, at most one of the two families
$(\phi_{M,2n})_{n\ge1}$ and $(\phi_{M,2n+1})_{n\ge1}$ is algebraically dependent.
\end{proposition}

\begin{proof}
Let $\rho_M=(M^2-1)\,\zeta(2)$ and $C_M(w)=M\sin x/\sin Mx$ with $x=\sqrt{6w/(M^2-1)}$. Then
$C_M\in\Q[[w]]$, $C_M(0)=C_M'(0)=1$, and by \eqref{eq:gauss} and the reflection formula
\[
\Phi_M(t)\,\Phi_M(-t)=\frac{M\sin\pi t}{\sin M\pi t}=C_M(\rho_Mt^2),\qquad
\log C_M(w)=\sum_{j\ge1}\frac{(M^{2j}-1)\,\zeta(2j)}{j\,\rho_M^{\,j}}\,w^j .
\]
Hence $C_M$ has positive coefficients, and
\[
\Phi_M(t)=\sqrt{C_M(\rho_Mt^2)}\;\exp\Bigl(\xi_M\,t+\sum_{i\ge1}\frac{(M^{2i+1}-1)\,\zeta(2i+1)}{2i+1}\,t^{2i+1}\Bigr).
\]
We apply Theorem~\ref{thm:abstract}, case (II), to the datum formed by $C_M$ and the single series
$g_0=1$, with the evaluation $X\mapsto\xi_M$, $T\mapsto\rho_M$, $Z_j\mapsto(M^j-1)\zeta(j)$. It is
admissible: it is injective on $A_N$ by \hypZ, and $x_0=X$ evaluates to $\xi_M>0$.
\end{proof}

\begin{remark}\label{rem:denominators}
The same substitution in \cite[\sect3]{FB} shows that, under \hypZ, the linear relations with
algebraic coefficients among $1,\phi_{M,1},\phi_{M,2},\dots$ form a space of dimension at most one:
the proof of \cite[Theorem~1.1]{FB} uses the series $C_1$ only through the fact that the
coefficients of its square root do not vanish. For $M=2$ this statement is contained in
\cite[Theorem~1.2]{Su}. At an individual point $a/M$ with $M\ge3$, the
Taylor coefficients of $\log\Gamma$ involve the values $\zeta(j,a/M)$ of the Hurwitz zeta function
for all $j\ge2$, which are not known to be expressible in terms of the numbers of \hypZ; only
their sums over $a$ are, as in \eqref{eq:gauss}.
\end{remark}

\subsection{Questions}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Do Theorem~\ref{thm:half} and Corollary~\ref{thm:joint} hold for the unnormalised families
$(\Gamma^{(2n)}(s))_{n\ge1}$ and $(\Gamma^{(2n+1)}(s))_{n\ge1}$ at half-integers $s$?
\item Is there any dependent family at all? This is \cite[Problem~6.3]{FB} at integers. The
algebraic independence of $\gamma$, $\log2$, $\pi$, $\zeta(3)$, $\zeta(5),\dots$, which extends
\cite[Problem~6.4]{FB}, would imply that no family is dependent, with or without normalisation.
\item Extend the results to the points $a/M$ with $M\ge3$, under suitable hypotheses on Hurwitz
zeta values, for instance of the type announced in \cite{LX} for $M=4$.
\end{enumerate}

\appendix
\section{Computer checks}\label{app:checks}

The ancillary file \texttt{verify.py} (Python, with SymPy for exact computer algebra and mpmath for
numerical evaluation) performs $68$ checks, all of which pass; it runs in about one minute. These
checks do not replace the proofs. They are of three kinds.

\emph{Series.} With $40$ exact terms: the two expansions of Lemma~\ref{lem:secant}, the positivity
of the coefficients of $C$, $\sqrt C$ and $\sqrt B$ for $C=C_{1/2}$ and $C=C_1$, the identity
$C'/\sqrt B=(1+2w\frac{d}{dw})\sqrt B$, and the properties of the series $C_M$ used in
Proposition~\ref{prop:denominators} for $3\le M\le7$.

\emph{The formal model.} For $N\in\{2,3\}$ and $s\in\{\half,\frac32,\frac52,-\half\}$, for $N=4$
and $s\in\{\half,\frac32,-\half\}$, and for $N=3$ and $s\in\{1,2,3\}$ with the series $C_1$: Lemmas \ref{lem:reflection}, \ref{lem:coordinates} and
\ref{lem:derivatives}, the degrees and leading coefficients asserted in Lemma~\ref{lem:limits}, and
those used in the three cases of the proof of Theorem~\ref{thm:abstract}. Here the derivations
$\delta_a$ and $\partial_a$ are computed from their definitions, by inverting a Jacobian matrix,
and not from Lemma~\ref{lem:derivatives}. Numerically, to $50$ digits, the values of the
polynomials $[t^n]\,g_sP$ at the constants of Section~\ref{sec:taylor} agree with the Taylor
coefficients of $\Gamma(s-t)/\Gamma(s)$ for $n\le6$ and
$s\in\{1,2,3,\half,\frac32,\frac52,-\half\}$.

\emph{Scenarios.} The proofs show more than the theorems state: for \emph{every} admissible
evaluation at most one tuple is dependent. This can be tested. Choose a tuple $\bU$ and an
irreducible polynomial $F$, and consider the hypersurface $F(\bU)=0$ in the space with coordinates
$X,T,Z_3,\dots$ If the Jacobian matrix of
$(F(\bU),V_1,\dots,V_m)$ has rank $m+1$ at one point of this hypersurface where $x_ax_b\ne0$, then
the entries
$V_1,\dots,V_m$ of another tuple $\bV$ are algebraically independent modulo $F(\bU)$. The script
computes such ranks exactly at random rational points, for $N=3$ and $N=4$, for the relations
$U_i=c$ with $c\in\{0,1,-\frac23\}$ and every entry $U_i$ of $\bU$, and for $U_1U_m=1$,
$U_1U_m=-\frac23$, $U_m=U_1^2$ and $U_m=U_1^2+1$, where $U_1$ and $U_m$ are the first and the last
entry of $\bU$. The rank $m+1$ is attained in all $1352$ scenarios with $\bU$ and $\bV$ among the tuples
at $\half,\frac32,\frac52,-\half$ allowed by Theorem~\ref{thm:halfgeneral}. For
Proposition~\ref{thm:cross} the script works in the polynomial ring in $W,X,T,Z_3,\dots$, where $W$
stands for $\log 2$ and the tuples at half-integers are transported by the substitution
$X\mapsto X+2W$, $T\mapsto3T$, $Z_j\mapsto(2^j-1)Z_j$; the rank $m+1$ is attained in all $1248$
scenarios with one tuple at $1$ or $2$ and the other at $\half$, $\frac32$ or $-\half$. As negative
controls, the rank drops, as it must by Proposition~\ref{prop:reflection}, for the even tuples at
$\frac32$ and $-\half$ under the relation $E_{3/2,1}=1$, and for the odd tuples at these points
under the relation $O_{3/2,2}=1$.

\subsection*{Acknowledgements}
This note grew out of the lecture of Javier Fres\'an at EPFL on December 16, 2026 and of a short
conversation with him about Euler's constant. I thank him warmly.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from the AI system Claude (Anthropic), which
was used for the literature search, for the numerical experiments that led to the results, and for
help with the derivation and the drafting of the proofs and of the manuscript. The author has
verified all statements and proofs and takes full responsibility for the content of this note.

\end{document}